\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=153mm,textheight=232mm,headheight=14pt,headsep=7mm,footskip=11mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor,fancyhdr}
\usepackage[unicode,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{HTML}{19364A}
\definecolor{link}{HTML}{115B6A}
\hypersetup{colorlinks,linkcolor=link,citecolor=link,urlcolor=link,
 pdftitle={Mixed Moments of Hook Counts in Integer Partitions},pdfsubject={Mixed moments, cyclotomic denominators and a joint Gaussian limit},
 pdfkeywords={integer partitions, hook lengths, mixed moments, joint cumulants, Maya diagrams, roots of unity},
 pdflang={en-GB},pdfdisplaydoctitle=true,
 pdfauthor={Fedor B. Lyudogovskiy}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}\newcommand{\E}{\mathbb E}\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}\newcommand{\ii}{\mathrm i}\newcommand{\dd}{\mathrm d}
\newcommand{\br}[1]{\langle #1\rangle_q}
\newcommand{\parts}{\mathcal P}
\newcommand{\M}{\mathcal M}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\mtu}{\href{https://pages.mtu.edu/~wjkeith/PartitionsSpecialtySeminar/Philip-Cuthbertson-Feb2026.pdf}{Seminar slides}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Mixed Moments of Hook Counts\\[4pt] in Integer Partitions\par}
\vspace{11pt}
{\large Fedor B. Lyudogovskiy\par}
\smallskip
{\small\href{https://orcid.org/0000-0001-6405-8744}{ORCID 0000-0001-6405-8744}}
\end{center}
\begin{abstract}
Let $H_k$ count the hooks of length $k$ in an integer partition. For $r$ prescribed lengths with sum $S$, allowing repetitions, we divide the generating function for the product of the counts by the partition generating function. Multiplication by $(q;q)_S$ gives a polynomial in $\Z[q]$ of degree $S(S+1)/2$ whose order at zero is the largest length. We determine both extreme coefficients. The leading coefficient is $(-1)^{S+r}$ times the product of the lengths, correcting the sign in Cuthbertson's conjecture. The joint cumulants are rational functions with at most simple poles and satisfy a reciprocity law. For minimal signed relations we express the polar coefficient as a sum over paths. Every primitive $S$th root of unity is a pole of both the moment and the cumulant. We determine the reduced denominator for two lengths, including a cancellation at fourth roots, and the pole order at $-1$ for any list. For uniform partitions of $n$, we obtain asymptotic formulae for mixed moments, the constant term in the covariance and a joint Gaussian limit with convergence of all mixed moments.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 05A17. Secondary 05A15, 11P82, 60F05.}

\section{Introduction and main results}\label{intro}

In the Young diagram of a partition $\lambda$, the hook at a cell consists of the cell itself, the cells to its right in the same row and the cells below it in the same column. Write $H_k(\lambda)$ for the number of cells whose hooks have length $k$. Thus $H_1$ is the number of distinct part sizes. A product $H_aH_b$ counts ordered choices of two cells in the \emph{same} diagram. For $a=b=k$ the cells may coincide, so $H_k^2=2\binom{H_k}{2}+H_k$. The last term counts coincident choices.

Write $|\lambda|$ for the size of $\lambda$. We use the partition generating function and the $q$-bracket
\begin{equation}\label{bracket}
 P(q)=\sum_\lambda q^{|\lambda|}=\prod_{j\ge1}(1-q^j)^{-1},\qquad
 \br{F}=\frac{1}{P(q)}\sum_\lambda F(\lambda)q^{|\lambda|}.
\end{equation}
The empty partition is included. When $0<q<1$, the bracket is expectation under the measure assigning mass $q^{|\lambda|}/P(q)$ to $\lambda$. For a single length, Han's product \cite[journal version, Theorem~1.5, (1.5)]{Han} gives
\begin{equation}\label{Han}
 \br{y^{H_k}}=\prod_{j\ge1}\big(1+(y-1)q^{kj}\big)^k,\qquad
 \mu_k:=\br{H_k}=\frac{kq^k}{1-q^k}.
\end{equation}
This determines all moments of $H_k$. For two lengths, Anible and Keith \cite[pp.~14--16, Corollary~1]{AK} obtained mixed identities for $\binom{H_1}{j}H_2$, including
\[
 \br{H_1H_2}=\frac{2(q^2+q^4+q^5)}{(1-q^2)(1-q^3)}.
\]
They asked for a simple generating function marking several hook lengths at once. For finitely many marks, the coefficient of $\prod_k(y_k-1)^{m_k}$ in $\br{\prod_k y_k^{H_k}}$ is $\br{\prod_k\binom{H_k}{m_k}}$. Multiplying by $\prod_k m_k!$ gives the mixed factorial moment. The change from falling factorials to ordinary powers is triangular in each variable. We use ordinary moments.

Let $I$ be a nonempty finite set of labels, with a positive integer length $k_i$ attached to each $i\in I$. We often specify $I$ by listing the lengths. Equal entries retain distinct labels. Put
\begin{equation}\label{notation}
 \begin{gathered}
 r=|I|,\quad S=\sum_{i\in I}k_i,\quad K=\max_{i\in I}k_i,\quad
 T_s=s(s+1)/2,\quad D_s=(q;q)_s=\prod_{j=1}^s(1-q^j),\\
 M_I(q)=\br{\prod_{i\in I}H_{k_i}},\qquad f_I(q)=D_S(q)M_I(q).
 \end{gathered}
\end{equation}
We call $S$ the weight of the list. In $M_I$ two or more labels may select the same cell. Subscripts $A\subseteq I$ restrict the list to $A$, with $M_\varnothing=1$. We fix an order on $I$ when writing $i<j$.

In a seminar on 26 February 2026, Cuthbertson \cite[PDF pp.~33--34]{Cu} stated the result for $(1,k)$ as a theorem and conjectured the polynomial form for arbitrary multisets. Theorem~\ref{poly} confirms the proposed order and degree. The leading coefficient on p.~34 requires the additional factor $(-1)^r$, as the example $f_{(1)}=q$ already shows. The sign for $(1,k)$ on p.~33 is unchanged.

\begin{thm}[Polynomial form]\label{poly}
The function $f_I$ belongs to $\Z[q]$, has order $K$ at zero and has degree $T_S$. Its extreme coefficients are
\begin{equation}\label{edges}
 \begin{aligned}
 [q^K]f_I&=\sum_{\ell=0}^{K-1}\prod_{i:\,k_i<K}
   \big(\one_{k_i\le\ell}+\one_{k_i\le K-1-\ell}\big),\\
 [q^{T_S}]f_I&=(-1)^{S+r}\prod_{i\in I}k_i=:L_I .
 \end{aligned}
\end{equation}
\end{thm}

The fraction $f_I/D_S$ need not be in lowest terms. For $M_{1,2}$, for instance, the factor $1-q$ in $D_3$ cancels. To study such cancellations we use joint cumulants. Each moment is a sum over set partitions of $I$, with one cumulant per block, as in \eqref{blocks}. The key point is that each block contributes at most a simple pole.

\begin{thm}[Rationality and reciprocity]\label{rat}
The joint cumulant $\kappa_I$ of the counts $H_{k_i}$ under \eqref{bracket} is rational over $\Q$, vanishes at zero and is bounded at infinity. Its poles are simple and lie at roots of unity. A pole at a primitive $d$th root requires a relation
\begin{equation}\label{rel}
 0\ne\sum_{i\in I}\epsilon_i k_i\in d\Z,\qquad \epsilon_i\in\{0,1,-1\}.
\end{equation}
The rational continuations satisfy
\begin{equation}\label{recip}
 \kappa_I(q^{-1})+\kappa_I(q)=-\one_{r=1}\,k_{i_0},
 \qquad i_0\in I.
\end{equation}
\end{thm}

Call a label set \emph{admissible at $d$} if it admits \eqref{rel}, and \emph{minimal} if it is admissible but no proper subset is. The signs in \eqref{rel} may omit labels, but the integer sum must be nonzero. The difference of two equal lengths does not qualify. Let $p_d(I)$ be the largest number of pairwise disjoint minimal sets in $I$. We call a family attaining this size a \emph{maximum family}. Reduce $M_I$ over $\Q[q]$ and normalise its denominator to have constant term~$1$. Let $e_d(I)$ be the exponent of the cyclotomic polynomial $\Phi_d$ in this denominator. Thus $e_d=0$ means that $M_I$ is regular at every primitive $d$th root.

\begin{thm}[Poles forced by signed sums]\label{forced}
If $I$ is minimal at $d$, then $M_I$ and $\kappa_I$ have a common simple pole at every primitive $d$th root $\zeta$. Their coefficients of $t^{-1}$ at $q=\zeta e^{-t}$ agree and have sign $(-1)^{r-1}$. In general,
\begin{equation}\label{bound}
 e_d(I)\le p_d(I)\le\lfloor S/d\rfloor .
\end{equation}
The first inequality is an equality if \emph{every} family of $p_d(I)$ disjoint minimal sets covers $I$.
\end{thm}

The list $(1,1,1)$ at $d=2$ attains equality without a covering family, by Theorem~\ref{minus}. Even if one maximum family covers $I$, equality can fail (Section~\ref{questions}). For $d=S$ the full list is minimal, so every primitive $S$th root is a pole.

\begin{thm}[Two lengths]\label{two}
For $a,b\ge1$, let $U$ consist of all positive divisors of the nonzero entries of $(a,b,a+b,|a-b|)$. The poles of $\kappa_{a,b}$ are precisely the roots of unity whose orders belong to $U$. The pole orders of $M_{a,b}$ are
\begin{equation}\label{twoeq}
 e_d(a,b)=\one_{d\in U}+\one_{d\mid\gcd(a,b)}
    -\one_{\{d=4,\ \{a,b\}=\{2,4m\}\ \text{for some }m\ge1\}} .
\end{equation}
\end{thm}

\begin{thm}[The pole at minus one]\label{minus}
If $m$ lengths are even and $\ell$ are odd, counted with multiplicity, then $e_2(I)=m+\lfloor \ell/2\rfloor$.
\end{thm}

\noindent\emph{Method.} In the binary word encoding the boundary of a Young diagram, each hook of length $k$ corresponds to a zero followed at distance $k$ by a one. A suitably chosen random shift of the word makes the sites independent and leaves the counts unchanged. In a joint cumulant only connected configurations of pairs survive. There are finitely many up to translation. Summing over translates gives a telescoping identity, while averaging over a logarithmic interval gives the local expansions at roots of unity.

\emph{Related statistics.} Chen, M\"oller and Zagier \cite[preprint, \S13]{CMZ} introduce the counts $N_k=H_k$ and use \emph{hook-length moments} for the power sums $\mathcal T_p=\sum_{k\ge1} k^{p-1}H_k$. See also Wang and Zhou \cite[\S2.4, (40)--(42)]{WZ}. The bracket of $\mathcal T_p$ is a weighted sum of the means $\mu_k$. Here we take products of counts at prescribed lengths in the same diagram. In the border strip moments of van Ittersum \cite[preprint, \S7.2]{VI}, successive removals change the diagram. Panova \cite{Panova} proves polynomiality in the size of the partition under Plancherel measure.

Sections~\ref{words} and~\ref{rational} prove Theorems~\ref{poly} and~\ref{rat}. Sections~\ref{local}--\ref{den} determine which poles must occur and give an exact test for the reduced denominator. Section~\ref{coeff} studies the coefficients of $f_I$. Section~\ref{asym} uses the pole at $1$ to obtain a joint Gaussian limit for uniform partitions of fixed size (Theorem~\ref{asymthm}). Appendix~\ref{append} gives a second proof of Theorem~\ref{poly} using part multiplicities.

\section{Partitions, charged words and connected correlations}\label{words}

\subsection{The charge and the hook correspondence}
We take a Maya diagram to be a word $(\eta_j)_{j\in\Z}$ of zeros and ones differing at finitely many places from the vacuum $\eta_j^0=\one_{j\le0}$. Ones are particles and zeros are holes. Its charge is $c=\sum_j(\eta_j-\eta_j^0)$. We record the construction to fix the origin, the direction of each pair and the normalisation of energy. See Dehaye, Han and Xiong \cite[preprint, Lemma~1.1]{DHX} for the boundary word with complementary bits, and Betea and Bouttier \cite[\S2]{BB} for the measure on charged partitions in half-integer coordinates.

\begin{lem}\label{bijection}
Such words are in bijection with pairs $(\lambda,c)$ of a partition and an integer. The particle positions in decreasing order and the hole positions in increasing order are given by
\begin{equation}\label{sites}
 b_i=\lambda_i+1-i+c,\qquad a_j=j-\lambda'_j+c\qquad (i,j\ge1),
\end{equation}
where $\lambda'$ is the conjugate partition. The energy and the two oriented counts satisfy
\begin{align}
 \sum_j j(\eta_j-\eta_j^0)&=|\lambda|+c(c+1)/2,\label{energy}\\
 \sum_j(1-\eta_j)\eta_{j+k}&=H_k,\qquad
 \sum_j\eta_j(1-\eta_{j+k})=H_k+k.\label{hook}
\end{align}
\end{lem}
\begin{proof}
For $N$ large there are $N+1+c$ particles at or above $-N$, the last at $-N$. Hence $b_i=1-i+c$ eventually. The differences $b_i-(1-i+c)$ decrease weakly to zero. Conversely a partition gives a strictly decreasing sequence with this tail and hence the specified charge. Translating the vacuum by $c$ costs $c(c+1)/2$, since the energy increment from $c-1$ to $c$ is $c$ for every integer $c$, and displacing its particles adds $\sum_i\lambda_i$.

The proposed holes increase strictly. The difference $b_i-a_j=\lambda_i-j+\lambda'_j-i+1$ is the hook length at $(i,j)$ inside the diagram and is negative outside. This excludes collisions with particles. Between $b_{i+1}$ and $b_i$ there are $\lambda_i-\lambda_{i+1}$ sites, accounted for by the indices $\lambda_{i+1}<j\le\lambda_i$. The list continues consecutively above $b_1$. Thus every hole occurs and the first count in \eqref{hook} follows. The second exceeds the first by $\sum_j(\eta_j-\eta_{j+k})=k$, by cancelling on a large finite interval.
\end{proof}

For $0<q<1$ and $z>0$ take independent sites with
\begin{equation}\label{odds}
 p_j=\Prob(\eta_j=1)=\frac{zq^j}{1+zq^j}.
\end{equation}
The defect probabilities $\Prob(\eta_j\ne\eta_j^0)$ are summable. The word is almost surely a finite perturbation and the vacuum has positive probability. By \eqref{energy}, the probability relative to the vacuum is $z^c q^{|\lambda|+c(c+1)/2}$. The charge is independent of the partition, whose law is \eqref{bracket}. Consequently, the joint law of any translation-invariant statistics of the word is independent of $z$. Moreover, by \eqref{odds} the ratio of the two single-pair probabilities in \eqref{hook} is $q^k$, so $\mu_k=q^k(\mu_k+k)$. This recovers the mean in \eqref{Han}.

\subsection{Local tests and joint cumulants}
A \emph{test} prescribes one bit at each site of a finite subset of $\Z$, with at least one bit of each kind. Its width is the largest site minus the smallest. We sum the indicator over all translates to obtain a statistic $F$. Both tails of the word are constant, so the count is finite. At charge zero it is $O_F(1+|\lambda|)$, since the width is fixed and all defects lie in $[-|\lambda|,|\lambda|]$. The brackets of all fixed products therefore converge absolutely and locally uniformly on $|q|<1$.

For a family of such statistics $F_i$, set $M_A=\br{\prod_{i\in A}F_i}$ and write $\parts(I)$ for the set of partitions of the labels. The ordinary joint cumulants and moments are related by
\begin{equation}\label{blocks}
 \kappa_I=\sum_{\pi\in\parts(I)}(-1)^{|\pi|-1}(|\pi|-1)!\prod_{A\in\pi}M_A,
 \qquad M_I=\sum_{\pi\in\parts(I)}\prod_{A\in\pi}\kappa_A .
\end{equation}
Indeed, take the logarithm and then the exponential of $\br{\prod_{i\in I}(1+u_i F_i)}$ modulo $u_i^2$ for all $i$. Factorisation inside the logarithm shows that the joint cumulant vanishes whenever the labels split into two nonempty independent groups. In particular a constant argument gives zero in orders greater than one.

\begin{lem}[Connected placements]\label{place}
A \emph{placement} is a tuple of shifts of the labelled tests, up to simultaneous translation. Join two labels if their shifted tests share a site. There are finitely many connected placements. Anchor each at its leftmost site, taken to be zero. For $0<q<1$ and $z>0$, compute the joint cumulant of its indicators using \eqref{blocks} and the independent sites in \eqref{odds}. Let $R_I(z;q)$ be the sum of these cumulants. Equal tests retain their labels, with no symmetry factor. Then
\begin{equation}\label{sum}
 \kappa_I(q)=\sum_{j\in\Z}R_I(zq^j;q).
\end{equation}
The rational function $R_I$ vanishes at $z=0$ and $z=\infty$.
\end{lem}
\begin{proof}
First restrict all shifts to a finite interval. Multilinearity gives a sum of local cumulants. For fixed $q,z$, a test translated by $j$ has probability $O(q^{|j|})$, using a particle on the right tail and a hole on the left. For a tuple of shifts whose largest absolute value is $m$, each product of block probabilities is bounded by the probability of one such extreme test. The event for the block containing that test implies the test, and the other probabilities are at most one. There are $O_I((1+m)^{r-1})$ tuples at that maximum. The same bound applies to each product of block moments expanded before summation. It justifies passage to the limit in \eqref{blocks} and the regrouping below.

Independence gives zero for every disconnected placement. Adding each test along a spanning tree increases the span by at most its width. The total span is at most the sum of widths, proving finiteness. Translating all sites by $j$ replaces $z$ by $zq^j$. A block probability is zero for conflicting prescriptions and otherwise is a product over distinct sites. It vanishes at both ends because both bits are required.
\end{proof}

For hooks the placements are graphs on sites with labelled edges of prescribed lengths. Crossing edges with disjoint endpoints are independent. Coincident edges retain their labels and may occur even in one block of \eqref{blocks}.

\section{Rationality and particle--hole reciprocity}\label{rational}

Write $R=R_I$ for the sum over connected placements. Its partial fraction decomposition in $z$ over $\Q(q)$ has the form
\begin{equation}\label{pfrac}
 R(z;q)=\sum_{a\ge0,\ p\ge1} c_{a,p}(q)(1+zq^a)^{-p}.
\end{equation}
This finite sum has no polynomial part. Repeated sites in different blocks can produce powers $p>1$.

\begin{lem}[Summation over translates]\label{orbit}
The coefficients in \eqref{pfrac} satisfy
\begin{equation}\label{orbiteq}
 \sum_a c_{a,p}=0\quad(p\ge1),\qquad
 \kappa_I(q)=\sum_{a,p}a\,c_{a,p}(q).
\end{equation}
\end{lem}
\begin{proof}
Fix $0<q<1$. The sum in \eqref{sum} is meromorphic on $\C^\times$. On any compact annulus the two tails, after finitely many terms are removed, converge normally. Indeed $R(w;q)=O(w)$ at zero and $O(1/w)$ at infinity, so both tails are bounded termwise by $Cq^{|j|}$ on the annulus. Only the finitely many intervening terms can have poles there. By charge independence the sum is constant for $z>0$, hence everywhere by analytic continuation. At $z=-1$ the term with site $a$ contributes to the principal part only for $j=-a$. Each coefficient of $(1+z)^{-p}$ must vanish. This gives the first identity for all $0<q<1$ and hence in $\Q(q)$.

Put $G_p(x)=(1+x)^{-p}$. For each $j$, the first identity allows us to subtract $G_p(zq^j)$ from $G_p(zq^{j+a})$ inside the finite sum. Summing the difference from $j=-N$ to $N$ leaves $a$ terms at each end with opposite signs. The end limits $G_p(0)=1$, $G_p(\infty)=0$ give $a$ as $N\to\infty$. This proves the second identity without separating divergent series.
\end{proof}

The first identity in \eqref{orbiteq} says that the $q$-discrete residues vanish on a single multiplicative orbit, in the normalisation of \eqref{pfrac}. Compare Chen and Singer \cite[preprint, \S2.3]{CS}. Here the vanishing comes from charge independence. For an individual placement we always have $\sum_{a,p}c_{a,p}=0$ by evaluation at zero. This suffices for invariance of the weighted sum under a change of anchor. Cancellation for each fixed $p$ can fail for that placement. Two coincident edges of length one have local covariance $v(1-v)$, where $v=zq/((1+z)(1+zq))$. Its two coefficients with $p=2$ sum to $-2q^2/(1-q)^2$.

\begin{prop}[Finite binary tests]\label{tests}
For any family of tests as in Lemma~\ref{place}, $\kappa_I$ is rational and bounded at infinity. Its poles are simple and can occur only at roots whose orders divide a nonzero difference of tested sites in some connected placement. If $\bar I$ denotes the family with all bits complemented, then
\begin{equation}\label{complement}
 \kappa_{\bar I}(q)=-\kappa_I(q^{-1}).
\end{equation}
\end{prop}
\begin{proof}
Rationality follows from \eqref{orbiteq}. A coefficient at site $a$ in \eqref{pfrac} is obtained by expanding in $1+zq^a$. At finite nonzero $q$, denominators introduced in doing this come only from $1-q^{b-a}$ for other sites $b$. The original bracket is regular at zero.

For $q=\zeta e^{-t}$, $t>0$, with $\zeta$ of order $d$, choose $|z|=1$ such that $z\zeta^a\ne-1$ for every integer $a$. The cancellations in \eqref{orbiteq} are rational identities. For $0<|q|<1$ the sites in \eqref{pfrac} have distinct denominators and the same finite telescoping applies whenever $zq^j\ne-1$ for all $j$. Thus \eqref{sum} holds on these rays without assigning probabilities to complex parameters. Uniformly for $y\ge0$,
\[
 |1+z\zeta^a y|\ge c(1+y)
\]
with $c>0$ depending only on the chosen rays. For $j\ge0$ consider a site required to be occupied and for $j<0$ a site required to be empty. The corresponding factors are $O(e^{-t|j|})$ uniformly for $0<t<1$, since the relative sites are bounded. All other factors are bounded. The sum is $O(1/t)$. Since $|q-\zeta|\sim t$, a pole of order $m$ would give growth of order $t^{-m}$ even along this one ray.

Replacing $(z,q)$ by $(1/z,1/q)$ complements the probabilities. In \eqref{pfrac} it changes $G_p(zq^a)$ into $(1-G_1(zq^a))^p$, with coefficients now taken at $1/q$. The constants cancel since $R(0;1/q)=0$, and the nonconstant binomial coefficients with signs sum to $-1$. The weight $a$ in \eqref{orbiteq} is independent of $p$. This proves \eqref{complement}. Applying it also to the complemented family gives boundedness at infinity from regularity at zero.
\end{proof}

For a general test we cannot omit the complement in \eqref{complement}. For example, the consecutive word $0101$ has mean $\sum_{i\ge2}q^{2i-1}(1-q^{i-1})=q^3/(1-q^2)-q^4/(1-q^3)$, since the two successive holes enclose one particle and the second is followed by at least one particle. Indeed $a_{j+1}-a_j-1=\lambda_j^{\prime}-\lambda_{j+1}^{\prime}=m_j$, the multiplicity of the part $j$. By the Euler product the $m_j$ are independent with $\Prob(m_j\ge h)=q^{jh}$ for $0<q<1$. Here we require $m_{i-1}=1$ and $m_i\ge1$. This mean is not odd under $q\mapsto1/q$.

\begin{proof}[Proof of Theorem~\ref{rat}]
In a connected hook placement two different sites are joined by a simple path. Their difference is the signed sum of the lengths along that path, with each label used at most once. Proposition~\ref{tests} gives \eqref{rel}. By \eqref{hook}, complementing a hook test adds $k$ to its count. A joint cumulant of order at least two is unchanged by these additions. Equation~\eqref{complement} now gives \eqref{recip}. The empty diagram contributes zero to every nonempty hook moment, hence $\kappa_I(0)=0$ by \eqref{blocks}.
\end{proof}

\begin{proof}[First proof of Theorem~\ref{poly}]
At a primitive $d$th root each block with a pole (a \emph{polar block}) in \eqref{blocks} needs total length at least $d$ and contributes at most one to the order. The order of the moment is thus at most $\lfloor S/d\rfloor$, the multiplicity in $D_S$. Clearing all finite poles gives a polynomial. Its coefficients are integers by \eqref{bracket}, since $1/P$ has integral coefficients.

By \eqref{recip} only singleton blocks remain in the limit at infinity, each giving $-k_i$. The leading term of $D_S$ is $(-1)^S q^{T_S}$, giving the degree and the second identity of \eqref{edges}.

No hook exceeds the area. At area $K$ a hook of length $K$ occupies the whole diagram, which must be $(K-\ell,1^\ell)$. Its top left cell supplies the unique hook of length $K$. The remaining row and column supply one hook of each length up to $K-1-\ell$ and $\ell$, respectively. Both $D_S$ and $1/P$ have constant term one, proving the first identity of \eqref{edges}. The one-row diagram alone gives a positive contribution.
\end{proof}

\section{Local expansions at roots of unity}\label{local}

When $q$ approaches a root of unity, distinct sites may acquire the same phase. Individual coefficients $c_{a,p}$ can then diverge. Instead of specialising these coefficients, we average the local cumulants over a family of rays. The resulting formula gives both the polar and the regular terms.

Let $\zeta$ have order $d$. For a rational function $F(x)$ vanishing at zero and infinity, with poles only at points $-\xi^{-1}$ for $\xi^d=1$, define
\begin{equation}\label{Lambda}
 F(x)=\sum_{\xi^d=1,\ p\ge1}\frac{C_{\xi,p}}{(1+\xi x)^p},\qquad
 \Lambda_d(F)=-\sum_{\xi,p} C_{\xi,p}\mathcal H_{p-1},
 \qquad \mathcal H_j=\sum_{i=1}^j\frac1i .
\end{equation}
Here $\mathcal H_0=0$. Combine fractions at the same phase before applying $\Lambda_d$.

\begin{prop}[Local expansion]\label{jet}
For the test families of Proposition~\ref{tests}, put $\mathcal A_I(t)=t\kappa_I(\zeta e^{-t})$. In a neighbourhood of zero one has the convergent expansion
\begin{equation}\label{jets}
 \mathcal A_I(t)=\sum_{\nu\ge0}\frac{t^\nu}{\nu!}\,
 \Lambda_d\!\left(\left.(-q\partial_q)^\nu R_I(x;q)\right|_{q=\zeta}\right).
\end{equation}
Differentiate at fixed $x$, then set $q=\zeta$ and combine the fractions at each phase.
\end{prop}
\begin{proof}
Choose $z$ as in Proposition~\ref{tests}. For $q=\zeta e^{-t}$ with $t>0$, replace $z$ in \eqref{sum} by $ze^u$ and average over $0\le u\le dt$. The full sum is independent of $u$ by the telescoping argument in Proposition~\ref{tests}. Its tails converge uniformly here by the ray bound, since $1\le e^u\le e^d$ for $0<t\le1$. In the residue class $j=b+dn$, the intervals of $u-jt$ tile the real line up to their endpoints. Absolute convergence permits this regrouping. The averaging factor $1/(dt)$ becomes $1/d$ on multiplication by $t$. Setting $y=e^{u-jt}$ gives the exact identity
\begin{equation}\label{rays}
 t\kappa_I(q)=\frac1d\sum_{b=0}^{d-1}
 \int_0^\infty R_I(z\zeta^b y;q)\,\frac{\dd y}{y}.
\end{equation}
At $t=0$, dividing $1+z\zeta^b yq^a$ by $1+y$ gives a point on the segment from $1$ to $z\zeta^{b+a}$. None of these finitely many segments contains zero. By compactness, the lower bound on the modulus of this quotient persists in a small complex disc about $t=0$. Only exponentials and rational operations occur here, so no choice of branch is needed. In each nonzero block probability at least one factor vanishes at each end. This gives a uniform integrable bound $O(\min(y,1/y))$ with respect to $\dd y/y$. Thus the right side is holomorphic, and Cauchy's formula on a smaller disc permits every fixed differentiation inside the integral. The left side extends holomorphically by simplicity of the possible pole. Equality on the positive interval identifies the germs.

After differentiation and specialisation, the integrands have the form in \eqref{Lambda}. For any such $F$ and $|z|=1$ with $z\zeta^b\ne-1$ for every $b$, we claim
\[
 \frac1d\sum_{b=0}^{d-1}\int_0^\infty F(z\zeta^b y)\,\frac{\dd y}{y}=\Lambda_d(F).
\]
In the partial fraction expansion of $F$, subtract and add $C_{\xi,p}/(1+\xi x)$ in each term. The remaining simple terms have zero average pointwise over the $d$ rays, since rotation permutes the phases and $\sum C_{\xi,p}=F(0)=0$. For adjacent powers, writing $a=\xi z\zeta^b$, we have
\[
 \int_0^\infty\!\big((1+ay)^{-p}-(1+ay)^{1-p}\big)\frac{\dd y}{y}
 =-a\int_0^\infty(1+ay)^{-p}\dd y=-\frac1{p-1}\qquad(p\ge2).
\]
Summing the differences gives $-\mathcal H_{p-1}$ and proves the claim, hence \eqref{jets}.
\end{proof}

For hook counts we call the coefficient of $t^{-1}$ the \emph{radial coefficient} and write
\begin{equation}\label{rho}
 \rho_I(\zeta)=\mathcal A_I(0)=\lim_{t\to0}t\,\kappa_I(\zeta e^{-t}).
\end{equation}
The residue in the variable $q$ is $-\zeta\rho_I(\zeta)$. Inversion sends $(\zeta,t)$ to $(\bar\zeta,-t)$, so \eqref{recip} gives $\rho_I(\bar\zeta)=\rho_I(\zeta)$. These numbers are conjugates because $\kappa_I\in\Q(q)$. They are therefore real, and
\begin{equation}\label{rebuild}
 \kappa_I(q)=\sum_\zeta \rho_I(\zeta)\frac{q}{\zeta-q},
\end{equation}
where the sum is over the candidate roots in Theorem~\ref{rat}. The difference has no finite pole, is bounded at infinity and vanishes at zero. Letting $q\to\infty$ in \eqref{rebuild} and using \eqref{recip} gives $\sum_\zeta\rho_I(\zeta)=\one_{r=1}k_{i_0}$.

We shall also apply \eqref{rays} after regrouping local summands. In particular, a term $F(x;q)$ can be translated to $F(xq^j;q)$ for a fixed integer $j$. For real $t>0$ the rotation by $\zeta^j$ permutes the rays and the positive dilation $e^{-jt}$ preserves the logarithmic measure. This argument applies to terms that decay at both ends, including the centred expressions below. The sum over translates of a single placement need not be constant in the charge parameter.

\section{Signed sums and unavoidable poles}\label{paths}

\subsection{The coefficient of a minimal relation}
For $d\nmid b$ put
\[
 W_\zeta(b)=-\frac{\zeta^b}{(1-\zeta^b)^2}
   =\frac{1}{4\sin^2(\pi hb/d)},\qquad \zeta=e^{2\pi\ii h/d},\quad (h,d)=1.
\]
For a minimal list, a connected placement with a repeated phase must be a path. This observation gives an explicit formula for the radial coefficient.

\begin{prop}[Path formula]\label{walk}
Suppose $I$ is minimal at $d$. Permute its labels in any order $\sigma(1),\ldots,\sigma(r)$, choose signs $\epsilon_j\in\{-1,1\}$, and set $x_0=0$, $x_j=\sum_{i=1}^j\epsilon_i k_{\sigma(i)}$. Sum over the orders and signs for which $x_r\in d\Z\setminus\{0\}$. Then
\begin{equation}\label{pathsum}
 \rho_I(\zeta)=\frac{(-1)^{r-1}}2\sum_{\sigma,\epsilon}
                  \prod_{j=1}^{r-1}W_\zeta(x_j).
\end{equation}
The same formula gives the coefficient of $t^{-1}$ in $M_I(\zeta e^{-t})$.
\end{prop}

\begin{proof}
\emph{From placements to paths.} Split the weighted sum in \eqref{orbiteq} by placement. A singular term requires two distinct congruent sites in the same placement. Any simple path joining them uses all labels by minimality, so the entire graph is a path. Conversely, in every walk in the statement no proper nonempty subset of the chosen signed steps can sum to a multiple of $d$. A nonzero such sum contradicts minimality directly. A zero sum can be deleted, leaving the full nonzero displacement on a proper subset. Apply this to consecutive segments. Thus the vertices are distinct, and the only congruent pair consists of the endpoints. Such a walk gives a placement up to translation. Each placement has just two readings, one from each endpoint, also for a single edge. The other reading reverses the order and negates all the signs. Reflected placements are identified only if they differ by translation. In particular equal lengths do not permit any division by multiplicity factorials.

\emph{Contraction.} Write $p_b=zq^b/(1+zq^b)$ and $v_b=p_b(1-p_b)$. At the starting site the bit factor is $1-\eta_0$ for a positive step and $\eta_0$ for a negative one. At the end it is $\eta_{x_r}$ for a positive last step and $1-\eta_{x_r}$ for a negative one. Denote the expectations of these factors by $U,V$. The local cumulant of the path is
\begin{equation}\label{contraction}
 U V\prod_{j=1}^{r-1}(-\epsilon_j\epsilon_{j+1})v_{x_j}.
\end{equation}
For $r=1$ the endpoint bits are independent and the product is empty. For $r\ge2$ separate the two occurrences of the bit at the first interior site into independent copies. The modified cumulant vanishes since the edge labels split into independent groups. On subtracting it in \eqref{blocks}, only partitions putting the two adjacent edges in one block remain. The difference at the shared site is the covariance of the two bit factors, namely $-\epsilon_1\epsilon_2 v_{x_1}$. Contracting those two labels gives a bijection with partitions of the shorter list with the same number of blocks and hence the same weight. The contracted variable is the product of the two remaining endpoint factors, multiplied by this covariance. Hence the same argument applies at the next shared site. The two outer factors finally contribute their means, proving \eqref{contraction}.

\emph{The two endpoints.} Return to the weighted sum in \eqref{orbiteq}. We may translate a single placement to start at zero even if some $x_j$ are negative. Indeed the change in its weighted sum is the translation times the sum of \emph{all} its partial fraction coefficients, zero by evaluation at $z=0$. This weaker cancellation holds separately for each placement.

At each interior site the partial fraction coefficients are regular in $q$ at $\zeta$, even for a double pole in $z$, since the phase there is unique. Of the two simple endpoint fractions, the one at site zero has weight zero. We have $U=(1-\epsilon_1)/2+\epsilon_1/(1+z)$ and $V=(1+\epsilon_r)/2-\epsilon_r/(1+zq^{x_r})$. To extract the coefficient at $x_r$, multiply by $1+zq^{x_r}$ and evaluate at $z=-q^{-x_r}$. The singular term in $U$ is then $\epsilon_1/(1-q^{-x_r})$, and each $v_{x_j}$ tends to $W_\zeta(x_j)$. Since
\[
 \lim_{t\to0}\frac{t x_r}{1-q^{-x_r}}=-1 ,
\]
the endpoint signs and weights together give $\epsilon_1\epsilon_r$, regardless of the sign of $x_r$. The full sign is therefore $\epsilon_1\epsilon_r\prod_{j<r}(-\epsilon_j\epsilon_{j+1})=(-1)^{r-1}$. Summing and dividing by the two readings proves \eqref{pathsum}. All proper blocks are regular, so \eqref{blocks} gives the same coefficient for the moment.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{forced}]
By minimality, any relation witnessing admissibility uses every label. Hence the sum in \eqref{pathsum} is nonempty and every product is positive. For the bound, each polar block in \eqref{blocks} contains a minimal set. Disjoint blocks give disjoint sets, each of weight at least $d$. If every maximum family covers $I$, any partition with $p_d(I)$ polar blocks must consist of those minimal sets alone. Conversely each such family contributes a term of that order, with common sign $(-1)^{r-p_d(I)}$. There is no cancellation. If $p_d(I)=0$, regularity already follows from the bound.
\end{proof}

For a nonmonotone example, take $(2,3,6)$ and $d=7$. The relation $-2+3+6=7$ is minimal, and up to simultaneous reversal of signs it is the only one. Orient each path towards positive total displacement. The six orders of the steps give
\[
 \rho_{2,3,6}(\zeta)=2\big(W_\zeta(2)W_\zeta(3)
 +W_\zeta(2)W_\zeta(6)+W_\zeta(3)W_\zeta(6)\big).
\]
The second partial sum is congruent to minus the last step. In fact $\rho_{2,3,6}(\zeta)=2$ for every primitive seventh root $\zeta$. The three numbers $W_\zeta(j)^{-1}$ for $j=2,3,6$ represent the three classes up to sign and are the roots of $Y^3-7Y^2+14Y-7$. To see this, divide $1+z+\cdots+z^6$ by $z^3$ and put $Y=2-z-z^{-1}$. The pairwise products of the reciprocals sum to $7/7=1$. Here $7$ divides no positive subsum.

\subsection{Primitive roots of order \texorpdfstring{$S$}{S} and the least common denominator}
\begin{cor}\label{top}
Both $M_I$ and $\kappa_I$ have a simple pole at every primitive $S$th root. For $\zeta=e^{2\pi\ii h/S}$, $(h,S)=1$, and $b_j=\sum_{i=1}^j k_{\sigma(i)}$,
\begin{equation}\label{topform}
 \lim_{q\to\zeta}(1-q^S)M_I(q)
 =(-1)^{r-1}S\sum_\sigma
       \prod_{j=1}^{r-1}\frac{1}{4\sin^2(\pi h b_j/S)} .
\end{equation}
The same limit holds for $\kappa_I$. Also $e_1(I)=r$. The least common denominator of all $M_I$ of weight at most $s$ is precisely $D_s$.
\end{cor}
\begin{proof}
At $d=S$ every proper subset has weight less than $d$. The full list is minimal and every admissible walk is monotone. The two directions account for the factor two, and $(1-q^S)/t\to S$. At $d=1$ the minimal sets are singletons. For each $1\le d\le s$ take $d\lfloor s/d\rfloor$ copies of the length one. The minimal sets consist of any $d$ labels, so every maximum family covers the list. This attains the full exponent $\lfloor s/d\rfloor$ for that $d$. Theorem~\ref{poly} supplies the common multiple.
\end{proof}

For a single label the empty product in \eqref{topform} gives $S$, including $S=1$. For $r$ copies of $k$, $\zeta^k$ has order $r$ and $\prod_{j=1}^{r-1}|1-\zeta^{jk}|^2=r^2$ by evaluating $(x^r-1)/(x-1)$ at $1$. Thus the limit is $(-1)^{r-1}S r!/r^2$.

\section{Reduced denominators}\label{den}

\subsection{An exact test at a single root}
For a fixed list one can compute the reduced denominator as $D_S/\gcd(D_S,f_I)$ with the gcd normalised at zero. By Theorem~\ref{poly}, areas through $T_S$ suffice. The local expansion gives an alternative that avoids enumerating partitions by size.

\begin{prop}[Local criterion]\label{criterion}
Fix one primitive $d$th root $\zeta$. For $1\le h\le p_d(I)$ set
\begin{equation}\label{localtest}
 c_h=\sum_{\substack{\pi\in\parts(I)\\|\pi|\ge h}}
        [t^{|\pi|-h}]\prod_{B\in\pi} \mathcal A_B(t),\qquad
 e_d(I)=\max\big(\{0\}\cup\{h:c_h\ne0\}\big),
\end{equation}
where $\mathcal A_B(t)=t\kappa_B(\zeta e^{-t})$ is given by \eqref{jets}. The criterion for $e_d$ is exact over $\Q(\zeta)$ and uses derivatives of order at most $r-1$.
\end{prop}
\begin{proof}
A term with $|\pi|$ blocks in \eqref{blocks} has the prefactor $t^{-|\pi|}$. This gives the stated coefficient at every negative power $t^{-h}$. The bound \eqref{bound} excludes larger orders. In \eqref{jets} the merged partial fractions have coefficients in $\Q(\zeta)$ and the harmonic numbers are rational. Each requested degree $|\pi|-h$ is at most $r-1$. Since $q-\zeta=-\zeta t+O(t^2)$, the local order is unchanged. The polynomial $\Phi_d$ is irreducible over $\Q$ and has distinct roots. Thus every copy of $\Phi_d$ in the reduced denominator contributes one to the pole order at each primitive root, and no other factor contributes there.
\end{proof}
If $p_d=0$ the maximum is simply $0$. A regular block $B$ has $\mathcal A_B(t)=t\kappa_B(\zeta)+O(t^2)$ and can contribute through the linear term. The pair $(2,4)$ below illustrates the resulting cancellation.

\subsection{Centred site variables}
For $X_j=\eta_j-p_j$ write $v_j=p_j(1-p_j)$ and $L_{a,j}=1-p_{j-a}-p_{j+a}$. The centred indicator at $j,j+a$ is $(1-p_j)X_{j+a}-p_{j+a}X_j-X_jX_{j+a}$. Summing gives
\begin{equation}\label{centre}
 H_a-\mu_a=\sum_j L_{a,j}X_j-\sum_j X_jX_{j+a}.
\end{equation}
These sums converge absolutely in every fixed $L^p$ for real parameters, $1\le p<\infty$, since $\|X_j\|_p=O(q^{|j|/p})$. Distinct square-free centred monomials are orthogonal. In products of three monomials, an index occurring just once likewise gives zero.

The second and third cumulants are centred moments. We explain why the averaging in \eqref{rays} still applies after the expansion in \eqref{centre}. At each placement expand the centred indicators before taking expectations, and use independence at distinct sites. For two or three labels a disconnected family of monomial supports has an isolated label. Its monomial has mean zero and the term vanishes. For the surviving terms the original tests are therefore connected as well. Anchor one site of the surviving monomials at zero. Each linear term at a site $j$ comes from one of just two shifts, with combined coefficient $L_{a,j}$. The change of origin is justified by the argument after \eqref{rebuild}, with at least one centred site moment giving decay at both ends. Thus the local formulae use only finite rational operations before integration, with no probabilistic interpretation required for complex parameters.

\begin{lem}[Pair coefficients]\label{pairlemma}
For $u=\zeta^a$, $w=\zeta^b$ and $a\ne b$ one has
\begin{equation}\label{pairtab}
 \rho_{a,b}(\zeta)=
 \begin{cases}
  1/3 &u=w=1,\\
  4/|u-w|^2 &\text{exactly one of }u,w\text{ equals }1,\\
  -1 &u=w=-1,\\
  -2/|1-u|^2 &u\ne\pm1,\ w=u^{\pm1},\\
  0 &\text{otherwise}.
 \end{cases}
\end{equation}
For $a=b$, $\kappa_{a,a}=a q^a/(1-q^{2a})$. Thus $\rho_{a,a}$ is $1/2$ at $u=1$, $-1/2$ at $u=-1$, and zero elsewhere.
\end{lem}
\begin{proof}
Set $y=e^s$ in \eqref{Han}. The second derivative of the logarithm at $s=0$ is $a\sum_{j\ge1}(q^{aj}-q^{2aj})$, proving the diagonal assertion. For distinct lengths with $u,w\ne1$, admissibility means that $u=w$ or $uw=1$. The pair is then minimal. If both phases are $-1$, all four sign choices contribute for each order in \eqref{pathsum} and $W_\zeta(a)=1/4$. Otherwise precisely two sign choices contribute for each order and $W_\zeta(a)=W_\zeta(b)=1/|1-u|^2$. Distinctness ensures that a difference chosen here is nonzero.

By symmetry it remains to consider $u=1$. For distinct lengths only products of two linear terms in \eqref{centre} survive, giving $\sum_j v_j L_{a,j}L_{b,j}$. At $x=zq^j$ write
\[
 L_{b,j}=L(x,q^b),\qquad L(x,w)=\frac{1-x^2}{(1+wx)(1+x/w)}=L(x,w^{-1}).
\] Thus \eqref{rays} at $t=0$ averages the integral of
\[
  \frac{(1-x)^2\,\dd x}{(1+x)^2(1+wx)(1+x/w)}
\]
along the permitted rays. For $w=1$ the integral on each ray is $1/3$, by the substitution $p=x/(1+x)$ and the polynomial primitive of $(1-2p)^2$. For $w\ne1$ the double-pole term at $-1$ is $4(1+x)^{-2}/|1-w|^2$, whose integral is $4/|1-w|^2$. The remainder is a sum of simple fractions $c_\xi/(x+\xi)$ with $\xi^d=1$. This includes $w=-1$, when the factors at $1$ cancel. The remainder is $O(x^{-2})$, so $\sum c_\xi=0$. At fixed $y>0$ the sum of $x/(x+\xi)$ over $x=z\zeta^b y$, $0\le b<d$, is independent of $\xi$, by permutation of the rays. The remainder therefore cancels pointwise on summing over the rays, before integration against $\dd y/y$. Its individual simple fractions need not be integrable. This proves \eqref{pairtab}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{two}]
The lemma gives the stated pole set for the cumulant, including $a=b$. In $M_{a,b}=\mu_a\mu_b+\kappa_{a,b}$ a double pole survives when both phases are one. When neither is one the product of means is regular. For $u=1\ne w$ the coefficient of $t^{-1}$ is
\begin{equation}\label{cancel}
 \frac{bw}{1-w}+\frac{4}{|1-w|^2}.
\end{equation}
Its imaginary part can vanish only for $w=-1$. The real part then equals $1-b/2$, so cancellation requires $b=2$. In that case $\zeta^2=-1$ means $d=4$ and the other length is divisible by four. This proves \eqref{twoeq}.
\end{proof}

For instance, \eqref{pairtab} and \eqref{rebuild} give
\begin{equation}\label{example24}
 \kappa_{2,4}=\frac{4q^4}{(1+q^2)(1-q^6)},\qquad
 M_{2,4}=\frac{4q^4(1+2q^4)}{(1-q^2)(1-q^6)} .
\end{equation}
Indeed, the first fraction has radial coefficients $1/3$ at $\zeta=\pm1$, $1$ at $\zeta=\pm\ii$ and $-2/3$ at the remaining sixth roots, and vanishes at zero. Adding $\mu_2\mu_4$ yields the second fraction. At $\ii$ the moment has value $3$, while the cumulant has a pole.

\subsection{Third cumulants for three phase patterns}
Triples enter the proof of Theorem~\ref{outside} in the exceptional case. They also arise at $-1$ when a matching leaves one odd label unpaired. Write
\[
 \mathcal B_{a,b}=\frac13+\frac16\one_{a=b},\qquad
 E=\one_{a=b}+\one_{a=c}+\one_{b=c}.
\]
Thus $\mathcal B_{a,b}=\rho_{a,b}(1)$. We give the three phase patterns needed below, with the phases in the order $(a,b,c)$.
\begin{lem}\label{trip}
Assume $a\le b\le c$ in the first row only. Then
\begin{equation}\label{triptab}
 \begin{array}{c|l}
 (\zeta^a,\zeta^b,\zeta^c)&\rho_{a,b,c}(\zeta)\\ \hline
 (1,1,1)& (2E-\one_{a=c}-2\one_{a+b=c})/30\\
 (1,1,-1)& -4/3+\one_{a=b}/3\\
 (-1,-1,-1)& -4+E-\one_{a=b=c}/2 .
 \end{array}
\end{equation}
In particular, for $a<b<c$ the third cumulant has a pole at $1$ exactly when $a+b=c$.
\end{lem}
\begin{proof}
Set $p=x/(1+x)$, $v=p(1-p)$, $h=1-2p$. The second and third centred site moments are $v$ and $vh$. A step of phase $+1$ preserves $(h,v)$, while a step of phase $-1$ changes it to $(1/h,-v/h^2)$. At the initial site the linear coefficients for these two phases are $h$ and $1/h$ respectively.

In \eqref{cubic}, the signs denote the phases $+1$ and $-1$. Row $j$ gives the contribution to the integrand in \eqref{rays}, with measure $\dd x/x$, from choosing $j$ quadratic terms in \eqref{centre}. Write $D=\one_{a=b=c}$ in all three columns. In the first column take $a\le b\le c$ and $T=\one_{a+b=c}$.
{\renewcommand{\arraystretch}{1.2}\setlength{\arraycolsep}{8pt}\begin{equation}\label{cubic}
\begin{array}{c|ccc}
 j & (+,+,+)&(+,+,-)&(-,-,-)\\ \hline
 0&vh^4&vh^2&v/h^2\\
 1&-6v^2h^2&2v^2/h^2-4v^2&6v^2/h^2\\
 2&2E v^2h^2&2\,\one_{a=b}\,v^2&-2E v^2/h^2\\
 3&-D v^2h^2-2T v^3&0&D v^2/h^2
\end{array}
\end{equation}}
For $j=0$ all three linear terms meet at one site. For $j=1$ both endpoints must support a linear term, in either order. For example, in the middle column the negative-phase edge contributes $2v^2/h^2$ and each positive-phase edge contributes $-2v^2$. For $j=2$ the two edges must coincide, since otherwise at least one endpoint occurs only once. The linear term can be at either end. Its site has a third centred moment and the other has a second. In the last column the two choices give $(vh)(1/h)(-v/h^2)$ and $v(-v/h^3)h$, respectively, for each equal pair.

For $j=3$ each vertex must have degree at least two. Thus either all edges coincide or they form a triangle. A triangle requires phase product one along the circuit, so only the first column permits it. The longest edge joins the extreme sites. The two shorter labelled edges can occur in either order, even when their lengths agree. This gives $-2T v^3$. For three identical edges the product is minus the two third centred moments, giving the other two entries.

The required integrals, averaged over the rays as in \eqref{rays}, are
\[
\begin{array}{c|rrrrrrr}
 F&vh^4&vh^2&v^2&v^2h^2&v^3&v/h^2&v^2/h^2\\ \hline
 \Lambda_d(F)&1/5&1/3&1/6&1/30&1/30&-1&-1/2 .
\end{array}
\]
For the first five entries use $\dd p=v\,\dd x/x$ and integrate polynomials from $0$ to $1$. The last two occur only for even $d$ and have differentials $\dd x/(1-x)^2$ and $x\,\dd x/(1-x^2)^2$. The primitives $1/(1-x)$ and $1/(2(1-x^2))$ give the displayed values on every permitted ray. Summing the columns proves \eqref{triptab}. The final assertion follows since the poles are simple. For instance, $\rho_{1,2,3}(1)=-1/15$, whereas $\rho_{1,1,2}(1)=0$ because the equal pair and the triangle give opposite contributions.
\end{proof}

\subsection{One length not divisible by the order of the root}
\begin{thm}\label{outside}
Let $\zeta$ be a primitive root of unity of order $d$. Suppose $d\mid a_i$ for $1\le i\le m$, where $m\ge1$, and $d\nmid b$. Then
\begin{equation}\label{outsider}
 e_d(a_1,\ldots,a_m,b)=m-\one_{\{\zeta^b=-1,\ b=2m\}} .
\end{equation}
In the exceptional case the coefficient of $t^{1-m}$ in the moment is $m+\frac12\sum_i a_i=S/2$. This includes the regular value when $m=1$.
\end{thm}
\begin{proof}
Every polar block contains at least one of the $a_i$. For a term of order $m$ the $a_i$ must lie in separate blocks. Thus $b$ is either a singleton or paired with one of the $a_i$. By Lemma~\ref{pairlemma} the coefficient of $t^{-m}$ is
\[
 \frac{bw}{1-w}+\frac{4m}{|1-w|^2},\qquad w=\zeta^b .
\]
As in \eqref{cancel}, this vanishes precisely for $w=-1$, $b=2m$.

Assume these equalities and write $A=\sum_i a_i$. The expansions needed from one- and two-label blocks are
\[
 \mu_b=-m+m^2t+O(t^2),\quad
 \mu_{a_i}=t^{-1}-a_i/2+O(t),\quad
 \kappa_{a_i,b}=t^{-1}+O(t).
\]
To see why the last expansion has no constant term, note that $a_i\ne b$. By the proof of Lemma~\ref{pairlemma} the integrand for $t\kappa_{a_i,b}$ with measure $\dd x/x$ is
\[
 \frac{x}{(1+x)^2}\,L(x,e^{-a_i t})L(x,-e^{-bt}).
\]
Here $x=z\zeta^j y$ on ray $j$ of \eqref{rays} is independent of $t$, as is $x/(1+x)^2$. Each $L$ is even in $t$ by inversion of its second argument. The integral is holomorphic near zero, so its linear term vanishes.

We now collect the coefficient of $t^{1-m}$. The partition into singletons contributes $m^2+mA/2$. The terms with one pair containing $b$ contribute $-(m-1)A/2$ in total.

If the $a_i$ occupy fewer than $m-1$ blocks, the pole order is too small. If they occupy exactly $m-1$ blocks, precisely two of them, say $a_i,a_j$, share a block. This requires $m\ge2$. For this pair, $b$ can stand alone, join one of the other $m-2$ labels or join the pair itself. By \eqref{pairtab} and the middle row of \eqref{triptab} the combined contribution is
\[
  -m\mathcal B_{a_i,a_j}+(m-2)\mathcal B_{a_i,a_j}
       -\frac43+\frac13\one_{a_i=a_j}=-2,
\]
even when $a_i=a_j$. Thus the coefficient is $m^2+A/2-2\binom m2=m+A/2>0$.
\end{proof}
For $m=1$ the pair sum is empty and the value is $1+a_1/2$, in agreement with \eqref{example24}. For $(4,4,4,6)$ at $d=4$ the moment is $9t^{-2}+O(t^{-1})$ after the possible cubic term cancels.

\subsection{The pole order at minus one}
\begin{proof}[Proof of Theorem~\ref{minus}]
Call a label even or odd according to its length. The minimal sets are even singletons and odd pairs. If $\ell$ is even, Theorem~\ref{forced} applies directly. Let $\ell=2h+1$ and denote the odd labels by $J$. For a subset $A\subseteq J$ of even cardinality, let $W(A)$ sum the products of the weights $\rho_{k_i,k_j}(-1)=-1+\one_{k_i=k_j}/2$ over all perfect matchings of $A$, with $W(\varnothing)=1$.

To attain the upper bound $m+h$, the minimal sets chosen inside the polar blocks must include all $m$ even singletons and $h$ odd pairs, leaving one odd label. It can stand alone, join an even label or enlarge an odd pair. Label $i$ contributes $-k_i/2$ on its own and $1$ with each of the $m$ even labels. Thus the coefficient of $t^{-(m+h)}$ is
\begin{equation}\label{match}
 C_*=\sum_{i\in J}(m-k_i/2)W(J\setminus\{i\})
       +\sum_{\substack{T\subseteq J\\ |T|=3}}\rho_T(-1) W(J\setminus T).
\end{equation}
Each partition with a triple is counted once, irrespective of how a pair inside the triple might have been chosen.

Group the odd labels into classes of equal length. Let $u$ count the classes of odd size, and put $a=(u-1)/2$. We claim that
\begin{equation}\label{valuation}
 2^{h+1} C_*\in\Z,\qquad v_2(2^{h+1}C_*)=a ,
\end{equation}
where $v_2$ denotes the exponent of two. In the first sum after scaling, the singleton multiplier $2m-k_i$ is odd. Each pair of equal lengths gives $-1$ and each unequal pair gives $-2$. At least $a$ unequal pairs are needed, since the free label and the ends of unequal pairs must account for all $u$ odd classes. Equality requires exactly one distinguished label from each such class. Choose the free one among them, match the remaining distinguished labels across classes, and match the others within each class. Conversely, removing the free label and the ends of the unequal pairs leaves even class sizes. The $2a+1=u$ removed labels must therefore meet each odd class exactly once, recovering all these choices uniquely.

The number of choices is odd at every step. Each odd class supplies one label, any of these $u$ labels may be free, and the number of perfect matchings on $2j$ labels is $(2j-1)!!$, including one for $j=0$. Hence an odd number of terms have valuation $a$.

In the second sum each triple has multiplier $4\rho_T(-1)$, equal to $-16,-12,-6$ for three, two or one distinct lengths, respectively. For three distinct lengths its valuation is four and at least $\max(0,a-1)$ unequal pairs remain. If a length repeats, deleting the triple changes the parity of only one class. At least $a$ unequal pairs remain and the multiplier is even by \eqref{triptab}. The second sum cannot affect \eqref{valuation}. This proves nonvanishing, including $h=0$. When $m=h=0$ it gives a nonzero regular value.
\end{proof}

\subsection{Repeated copies of a single length}
For a repeated length we extract the leading term directly from Han's product. The order of the phase $\zeta^k$ can be much smaller than $d$.

\begin{prop}\label{repeat}
For $r$ copies of $k$ write $D=d/\gcd(d,k)$ and $r=mD+s$ with $0\le s<D$. Then $e_d\le p_d=m$. For $s\le2$ equality holds except when $D=2$, $s=1$, $k=2m$, in which case $e_d=m-1$.
\end{prop}
\begin{proof}
A nonzero signed sum of copies of $k$ in $d\Z$ needs at least $D$ terms, and $D$ positive steps suffice. Thus the minimal sets are precisely the $D$-element subsets. This proves the bound and settles $m=0$ and $s=0$. Assume now $m\ge1$, $s\ge1$ and put $\omega=\zeta^k$, $X=e^u-1$. Coefficientwise in $u$, \eqref{Han} gives
\begin{equation}\label{repgen}
 \begin{aligned}
 \log\br{e^{uH_k}}
 &= k\sum_{j\ge1}\frac{(-1)^{j-1}X^j}{j}\frac{q^{kj}}{1-q^{kj}}
    = A(u)/t+B(u)+tB_1(u)+O(t^2),\\
 A(u)&=\sum_{\substack{j\ge1\\ D\mid j}}\frac{(-1)^{j-1}X^j}{j^2}.
 \end{aligned}
\end{equation}
At each degree in $u$ only finitely many $j$ occur. Here $B,B_1$ denote the constant and linear coefficients in $t$, respectively. Since $A$ starts in degree $D$, the coefficient of $t^{-m}$ in the moment is $(r!/m!)[u^r]A^m e^B$. Indeed higher powers of $A$ start beyond degree $r$. Since $A=(-1)^{D-1}X^D/D^2+O(u^{2D})$ and $s<D$, vanishing is equivalent to that of
\[
 [u^s](X/u)^{mD}e^B .
\]
We may take $\omega=e^{2\pi\ii/D}$ by Galois conjugacy. If $\omega=e^{2\pi\ii h/D}$, lift $h^{-1}\bmod D$ to a unit modulo $d$ by also imposing residue $1$ at primes dividing $d$ but not $D$. The corresponding automorphism preserves vanishing.

For $s\ge1$ the linear coefficient of the logarithm of this series is
$L=(mD-k)/2+(\ii k/2)\cot(\pi/D)$, by \eqref{Han}. This gives exactly the stated possibility of cancellation for $s=1$. For $s=2$ we have $D\ge3$. Here $B^{\prime\prime}(0)=k\omega/(1-\omega^2)$ by the diagonal case of Lemma~\ref{pairlemma}. Using $[u^2]\log(X/u)=1/24$, twice the coefficient of $u^2$ in $(X/u)^{mD}e^B$ is
\[
 L^2+\frac{mD}{12}+\frac{\ii k}{2\sin(2\pi/D)}.
\]
A zero imaginary part requires $k-mD=1/(2\cos^2(\pi/D))$. For $D\ge5$ this lies strictly between zero and one. For $D=3,4$ the candidates $k=3m+2,4m+1$ give real parts $1+m/4-(3m+2)^2/12$ and $1/4+m/3-(4m+1)^2/4$, both negative for $m\ge1$.

Finally let $D=2$, $s=1$, $k=2m$. In \eqref{repgen} each geometric fraction has constant term $-1/2$, so $B=-mu$. Also $B_1(0)=0$ and $[u]B_1=k^2/4$ from the $j=1$ term. Expanding $-X^2/4-X^4/16+O(X^6)$ gives
\[
 A=-\tfrac14 u^2 e^u(1+u^2/3+u^3/4+O(u^4)).
\]
Only $A^{m-1}e^B$ and $A^m e^B B_1$ enter at $t^{1-m}$, with the respective factorial divisors. Dividing the coefficient by $r!(-1/4)^{m-1}/(m-1)!$ gives
\[
 [u^3]e^{-u}(1+(m-1)(u^2/3+u^3/4))-\frac{k^2}{16m}
 =-\frac{4m+1}{12}\ne0 .
\]
The coefficient of $t^{1-m}$ is therefore nonzero, proving that the pole order drops by exactly one.
\end{proof}

\section{Coefficients and examples}\label{coeff}

\subsection{The two ends of the polynomial}
Write $A_n=\sum_{\lambda\vdash n}\prod_i H_{k_i}(\lambda)$. Since $D_S/P=1-2q+O(q^2)$, the coefficient following the lowest one is
\begin{equation}\label{low}
 [q^{K+1}]f_I=A_{K+1}-2A_K .
\end{equation}
Reciprocity expresses the highest coefficients in terms of small diagrams. Let $m_k$ be the multiplicity of $k$ in the list. Introduce marks $u_k$ for a finite set of lengths containing all the $k_i$ and put
\[
 \M(q,\boldsymbol u)=\br{\exp\!\left(\sum_k u_k H_k\right)},\qquad
 \partial_I=\left.\prod_{i\in I}\partial_{u_{k_i}}\right|_{\boldsymbol u=0}.
\]
The coefficient of $\prod_k u_k^{m_k}$ is $M_I/\prod_k m_k!$, so $\partial_I\M=M_I$. We work over $\Q(q)$ with formal marks. Enlarging the set of marks is compatible with setting the additional variables to zero.

\begin{cor}\label{reverse}
For every such set of marks,
\begin{align}
 \M(q,\boldsymbol u)\M(1/q,\boldsymbol u)&=\exp\!\left(-\sum_k k u_k\right),\label{mgf}\\
 q^{T_S}f_I(1/q)&=(-1)^S\partial_I
 \left(\frac{D_S(q)\exp(-\sum_k k u_k)}{\M(q,\boldsymbol u)}\right).\label{reversef}
\end{align}
In particular
\begin{equation}\label{upper}
 \begin{aligned}
 [q^{T_S-1}]f_I&=-L_I\one_{m_1=0},\\
 [q^{T_S-2}]f_I&=L_I\big((-1)^{m_1}-2^{1-m_2}\one_{m_1=0}\big)
       \qquad(S\ge2).
 \end{aligned}
\end{equation}
\end{cor}
\begin{proof}
The logarithm has the cumulants as its derivatives at zero. Apply \eqref{recip} and exponentiate. Equation~\eqref{reversef} follows from $D_S(1/q)=(-1)^Sq^{-T_S}D_S(q)$. Adjoin marks $1,2$ if necessary and put $X=e^{u_1}$ and $Y=e^{u_2}$. The row and column of area two each give $XY$, so
\[
 \M=1+(X-1)q+(2XY-X-1)q^2+O(q^3).
\]
For $S\ge2$ division gives $D_S/\M=1-Xq+(X^2-2XY)q^2+O(q^3)$. After multiplication by $\exp(-\sum k u_k)$, the factor $X$ makes every positive-order derivative in $u_1$ vanish, $X^2$ changes the sign per such derivative, and $Y$ halves the factor $-2$ per derivative in $u_2$. This gives \eqref{upper}. For $S=1$ use $f_{(1)}=q$. For fixed $j$, the division through $q^j$ needs only diagrams of area at most $j$.
\end{proof}

\subsection{Divisibility}
Cuthbertson \cite[PDF pp.~64--66]{Cu} suggested divisibility by the greatest common divisor of the lengths and pointed out the conjugation argument for parity. The representation by charged words gives a scaling identity and an additional factor of two when the divided list contains an even length.

\begin{prop}\label{arith}
Put $g=\gcd_{i\in I}k_i$ and write $I/g$ for the labelled list with lengths $k_i/g$. Then
\begin{equation}\label{runners}
 \kappa_I(q)=g\kappa_{I/g}(q^g),\qquad
 M_I(q)=\sum_{\pi\in\parts(I)}g^{|\pi|}\prod_{A\in\pi}\kappa_{A/g}(q^g).
\end{equation}
The coefficients of $M_I,PM_I,f_I$ are divisible by $g$ and are even if any length is even. If $I/g$ contains an even length they are divisible by $2g$.
\end{prop}
\begin{proof}
Each edge stays in a single residue class modulo $g$. On the class $b+g\Z$ the odds are $(zq^b)(q^g)^j$. The classes are independent and each supplies the divided statistics with parameter $q^g$ by charge independence. Cumulants add, proving \eqref{runners}. All cumulant series are integral by \eqref{blocks}.

Transpose the diagram and all its marked cells. A fixed point would require a self-conjugate diagram and each marked cell on the diagonal, where all hooks are odd. An even length therefore makes $PM_I$, hence $M_I$, even. The same holds for the cumulant since every term of \eqref{blocks} contains a block with that length. Applying this last observation to the divided list in \eqref{runners} gives the factor $2g$.
\end{proof}

\subsection{The product \texorpdfstring{$H_2H_3$}{H2 H3}}
At size three the row and column each contribute one to $A_3$, while $(2,1)$ has no hook of length two. At size four the row and column again contribute one each, the square contributes two, and neither $(3,1)$ nor $(2,1,1)$ has a hook of length three. Thus \eqref{low} gives $[q^4]f_{2,3}=4-2\cdot2=0$. With the normalisation of \cite[PDF pp.~51, 61]{Cu}, we obtain
\begin{equation}\label{example23}
 \begin{aligned}
 f_{2,3}={}&2q^3-4q^5+4q^6-2q^7-2q^8+4q^9\\
           &-10q^{10}+6q^{11}+2q^{12}+6q^{14}-6q^{15}.
 \end{aligned}
\end{equation}
Indeed, Lemma~\ref{pairlemma} gives
\[
 \kappa_{2,3}=\frac{2q^3(1+3q+q^2)}
 {(1-q^2)(1+q+q^2)(1+q+q^2+q^3+q^4)} .
\]
To check this, at orders $1,2,3,5$ the fraction has radial coefficients $1/3,1,4/3,-2/|1-\zeta^2|^2$, respectively, by $1-q^d\sim dt$ and $\zeta^d=1$. These exhaust its poles. It is bounded at infinity and vanishes at zero, so \eqref{rebuild} applies. Adding $\mu_2\mu_3$ and multiplying by $D_5$ gives \eqref{example23}. The coefficients in \eqref{example23} differ from those on both slides in degrees $4,5,6,8,9,10,11,12,13$.

\clearpage
\section{Asymptotic mixed moments and a Gaussian limit}\label{asym}

Write $\E_n$ for expectation under the uniform measure on partitions of $n$. Goh and Schmutz \cite{GS} proved a central limit theorem for $H_1$. Brennan, Knopfmacher and Wagner \cite{BKW} studied ascents of size at least $a$, counting the initial ascent from zero. By conjugation this count has the law of the number of part sizes of multiplicity at least $a$. Its bracket is $\sum_{j\ge1}q^{aj}=\mu_a/a$, so its mean at size $n$ is $\E_n H_a/a$. For $a=1$ the ascent count is $H_1$, and the constant terms in \eqref{constants} for its mean and variance agree with theirs. For any fixed hook length, Griffin, Ono and Tsai \cite[preprint, Theorem~1.1]{GOT} obtained asymptotic normality and the leading term of the variance. Bhowmik and Tsai \cite[Theorem~1.1]{BT} proved a local limit theorem for the same count. We study dependence between counts by a direct calculation in the framework of Grabner, Knopfmacher and Wagner \cite[\S2]{GKW}.

Keep the list fixed and put $C=\pi^2/6$, $t_n=\sqrt{C/n}$ and $B_{ij}=\mathcal B_{k_i,k_j}$.

\begin{thm}\label{asymthm}
For any fixed list, as $n\to\infty$,
\begin{equation}\label{first}
 \E_n\prod_i H_{k_i}
 =t_n^{-r}\left\{1+t_n\left(-\frac S2+\sum_{i<j}B_{ij}
                       +\frac{3r-r^2}{4C}\right)+O_I(t_n^2)\right\}.
\end{equation}
For two labels of lengths $a,b$, allowing $a=b$, we have
\begin{equation}\label{constants}
 \begin{aligned}
 \E_n H_a&=t_n^{-1}-a/2+1/(2C)+O_a(t_n),\\
 \operatorname{Cov}_n(H_a,H_b)
 &=\frac{\mathcal B_{a,b}-1/(2C)}{t_n}
   +\frac{\mathcal B_{a,b}}{2C}-\frac1{2C^2}+O_{a,b}(t_n).
 \end{aligned}
\end{equation}
For $s$ distinct fixed lengths let $\boldsymbol H$ be the vector of their counts and $\boldsymbol e$ the column of $s$ ones. Then, with convergence of all mixed moments,
\begin{equation}\label{clt}
 \sqrt{t_n}\,(\boldsymbol H-\boldsymbol e/t_n)
 \ \Longrightarrow\ N(0,V),\qquad
 V=\tfrac16\mathrm{Id}_s+\left(\tfrac13-\tfrac1{2C}\right)
                      \boldsymbol e\boldsymbol e^{\mathsf T}.
\end{equation}
Repeating a length repeats the corresponding coordinate in the limit. The conclusion, including moment convergence, also holds with each count centred at its exact mean.
\end{thm}

\begin{proof}
Here $z$ denotes the logarithmic variable in $q=e^{-z}$. As $z\to0$, the mean $\mu_k$ is $1/z-k/2+O(z)$ and the pair cumulant is $B_{ij}/z+O(z)$ by reciprocity and Lemma~\ref{pairlemma}. A block of size $j\ge2$ contributes at most $z^{-1}$ in place of the $j$ singleton factors. The first correction thus involves at most one pair. Consequently
\begin{equation}\label{laurent}
 M_I(e^{-z})=z^{-r}(1+\beta z+O_I(z^2)),\qquad
 \beta=-S/2+\sum_{i<j}B_{ij}.
\end{equation}

\smallskip\noindent\emph{The contour.}
For a multiplier $F$ holomorphic in $|q|<1$, Cauchy's formula on the circle of radius $e^{-\tau}$ gives
\[
 [q^n]P(q)F(q)=\frac{1}{2\pi\ii}
   \int_{\tau-\ii\pi}^{\tau+\ii\pi} e^{nz}P(e^{-z})F(e^{-z})\,\dd z,
 \qquad \tau=\sqrt{C/(n-1/24)}=t_n+O(t_n^3).
\]
Dividing the expression for $F=M_I$ by that for $F=1$ gives the expectation in \eqref{first}. Write $z=\tau+\ii\phi$. For $\tau\le|\phi|\le\pi$ the loss in $\log |P(e^{-z})|$ relative to $\phi=0$ is at least
\[
 \frac1{e^\tau-1}-\Re\frac1{e^{\tau+\ii\tau}-1}
 =\frac{1/2+o(1)}{\tau}.
\]
Indeed each term of $\log P=\sum_{j\ge1}1/(j(e^{jz}-1))$ has real part at most its value at $\phi=0$, and for $j=1$ the real part increases with $\cos\phi$.

For $\Re z\ge \tau/\sqrt2$ and $1\le j\le S$ we have $|1-e^{-jz}|\ge1-e^{-j\tau/\sqrt2}\gg_S\tau$. Theorem~\ref{poly} thus gives $M_A(e^{-z})=O_I(\tau^{-S})$ for every sublist $A$, both on the circle and throughout the deformation below. For a product of $r$ scaled, centred counts, the term indexed by $A$ has the additional factor $(-1)^{r-|A|}t_n^{|A|-r/2}$, which is $O_I(t_n^{-r/2})$.

On $|\phi|\le\tau$ the eta transformation \cite[(27.14.12)--(27.14.14)]{DLMF} gives
\begin{equation}\label{eta}
 P(e^{-z})=\sqrt{\frac{z}{2\pi}}\exp(C/z-z/24)
                \big(1+O(e^{-2\pi^2/\tau})\big).
\end{equation}
Indeed the remaining product is $P(e^{-4\pi^2/z})$ and $\Re(1/z)\ge1/(2\tau)$. We use the square root positive on the positive axis.

\smallskip\noindent\emph{First correction.}
On the central segment first replace $P$ by the main term of \eqref{eta}. The resulting exponential is $\exp((C/\tau)(z/\tau+\tau/z))$, of modulus at most $e^{2C/\tau}$. Deform this integral to $z=\tau e^{\ii\theta}$, $|\theta|\le\pi/4$, with radial segments to the original endpoints. The integrand is holomorphic throughout the deformation in $\Re z>0$. On a radial segment $z=\tau u e^{\pm\ii\pi/4}$, $1\le u\le\sqrt2$, and
\[
 \Re(z/\tau+\tau/z)=(u+u^{-1})/\sqrt2\le3/2.
\]
There $\Re z\ge\tau/\sqrt2$, so the multiplier is still bounded by a fixed power of $\tau^{-1}$. The radial segments, the error in \eqref{eta} and the outer part of the original contour are all $O_I(e^{(2C-\delta)/\tau})$ for some $\delta>0$.

Put $2\sin(\theta/2)=\sqrt{\tau/C}\,y$. The exponential including $e^{nz}$ becomes $e^{2C/\tau-y^2}$. For a multiplier $z^{-j}$, the factor $z^{1/2}\dd z$ and the Jacobian give, after removal of the common factor $(2\pi\sqrt{2C})^{-1}$ times $\tau^2 e^{2C/\tau}$, the integral
\[
 \tau^{-j} J_j,\qquad
 J_j=\frac1{\sqrt\pi}\int_{|y|\le 2\sin(\pi/8)\sqrt{C/\tau}}
    e^{-y^2}\frac{\cos((3/2-j)\theta)}{\cos(\theta/2)}\,\dd y .
\]
The sine part integrates to zero. In $v=2\sin(\theta/2)$ the even quotient is $1-(j-1)(j-2)v^2/2+O_j(v^4)$ uniformly on this compact arc. Extending the polynomial integrals to the line gives
\[
 J_j=1-\frac{(j-1)(j-2)}{4C}\tau+O_j(\tau^2).
\]
In particular $J_0\to1$, so the exponentially small errors remain negligible after division. Analyticity of $z^rM_I(e^{-z})$ at zero makes the relative remainder in \eqref{laurent} uniformly $O_I(\tau^2)$ on the arc. After division by the common factor its integral is $O_I(\tau^{2-r})$ by the Gaussian bound. The ratio is
\[
 \tau^{-r}\frac{J_r+\beta\tau J_{r-1}+O_I(\tau^2)}{J_0}
 =\tau^{-r}\left(1+\left(\beta+\frac{3r-r^2}{4C}\right)\tau+O_I(\tau^2)\right).
\]
Since $\tau/t_n=1+O(t_n^2)$ this proves \eqref{first}.

\smallskip\noindent\emph{Constant terms.}
For a Laurent monomial $z^{-j}$ on the central arc let $R_j=\tau^{-j}J_j/J_0$ denote its contribution to the ratio. Up to exponentially small errors $J_1=J_2=1$ and $J_0=1-\tau/(2C)$, by the triple-angle identity. Also $R_{-1}=\tau+O(\tau^2)$. Put $c=1/(2C)$. The mean follows from \eqref{first}. To obtain the constant term in the covariance, expand $\mu_a=z^{-1}-a/2+a^2z/12+O(z^3)$. In the difference between the average of $\mu_a\mu_b$ and the product of the two averages, the constants $-a/2,-b/2$ cancel. The cross terms from the linear parts and $z^{-1}$ contribute
\[
 \frac{a^2+b^2}{12}(1-R_1R_{-1})=O(\tau).
\]
Products of two positive powers, or of a cubic remainder with $z^{-1}$, are $O(\tau^2)$ even after averaging. Finally $\kappa_{a,b}(e^{-z})=\mathcal B_{a,b}/z+O(z)$ has no constant term. Since $R_2-R_1^2=-c/(\tau(1-c\tau)^2)$ up to exponentially small errors, the covariance is
\[
 R_2-R_1^2+\mathcal B_{a,b} R_1+O(\tau)
 =(\mathcal B_{a,b}-c)/\tau+c\mathcal B_{a,b}-2c^2+O(\tau),
\]
which proves \eqref{constants} because $1/\tau-1/t_n=O(t_n)$.

\smallskip\noindent\emph{Centred moments.}
Fix the order of the mixed moment. Return to the vertical contour and put $z=\tau+\ii\tau^{3/2}y$. At fixed $y$ the cumulants of the scaled and centred coordinates in \eqref{clt}, evaluated by the complex bracket at $e^{-z}$, tend in orders one, two and higher to
\[
 -\ii y,\qquad B_{ij},\qquad 0,
\]
respectively. Indeed $\sqrt{t_n}(1/z-1/t_n)\to-\ii y$, $t_n/z\to1$ and a block of size $j\ge3$ is $O_I(t_n^{j/2}/|z|)$ by Theorem~\ref{rat}. On $|\Im z|\le\tau$ the first cumulants are $O_I(1+|y|)$ and all others are bounded at each fixed order. Indeed $\sqrt{t_n}\,|1/z-1/\tau|\le\sqrt{t_n/\tau}\,|y|$. The exponential divided by $e^{2C/\tau}$ is $\exp(-Cy^2/(1+\ii\sqrt{\tau}\,y))$. It has modulus
\[
 \exp\!\left(-\frac{Cy^2}{1+\tau y^2}\right)\le e^{-Cy^2/2}
\]
and the exponential itself tends to $e^{-Cy^2}$ for fixed $y$. The factor $\sqrt{z/\tau}$ is bounded and tends to one. Extend the central integrand by zero for $|y|>\tau^{-1/2}$. For a moment of order $r$, \eqref{blocks} now gives a constant times $(1+|y|)^r e^{-Cy^2/2}$ as an integrable majorant. The limiting denominator integral is $\sqrt{\pi/C}$. Outside the central segment the exponential loss already proved absorbs the extra powers from centring, even after division by the factor $\tau^2$ in the denominator.

Apply dominated convergence to each fixed mixed moment. Index $B=(B_{ij})$ by the distinct lengths. By \eqref{blocks}, the exponential generating function of the limiting moments, interpreted coefficientwise, is
\[
 \sqrt{C/\pi}\int_\R
 e^{-Cy^2}\exp\!\left(-\ii y\boldsymbol e^{\mathsf T}\boldsymbol u+
                \boldsymbol u^{\mathsf T}B\boldsymbol u/2\right)\dd y
 =\exp(\boldsymbol u^{\mathsf T}V\boldsymbol u/2).
\]
The rank-one correction is $-\boldsymbol e\boldsymbol e^{\mathsf T}/(2C)$. The matrix $V$ is positive definite since $1/3-3/\pi^2>0$. All moments of each real linear combination therefore converge to those of a moment-determinate Gaussian. The method of moments and the Cram\'er--Wold theorem give joint convergence. Repeating coordinates is a linear map, so both convergence in law and convergence of moments carry over to repeated lengths. Exact centring changes the scaled vector by $O(\sqrt{t_n})$ by \eqref{constants}, so the same moment limits hold by the binomial theorem.
\end{proof}

\section{Cancellations and open questions}\label{questions}

Can one express the loss $p_d-e_d$ in \eqref{localtest} in terms of the lengths and their signed relations? Is $e_d=p_d$ for all odd $d$? For a repeated length, can the order drop when $m>0$ and $s\ge3$ in Proposition~\ref{repeat}?

Of the $2\,713$ nonempty multisets of weight at most $20$, only the $20$ lists of ones retained the full denominator $D_S$. Any other list, whatever its weight, loses a factor at $1$ since $e_1=r<S$. Does every list of ones retain $D_S$?

Of the $46\,014$ pairs $(I,d)$ with $S\le20$ and $1\le d\le S$, we found $65$ with $e_d<p_d$, namely $48$, $14$ and $3$ at orders $4$, $8$ and $12$, respectively. For a repeated length, $181$ pairs had $s\ge3$. Equality was automatic for the $100$ with $m=0$. All $81$ with $m>0$ had $e_d=m$.

\par\medskip\noindent\emph{The covering condition.} Take $d=4$ and $I=(1,2,3',3'',5)$, with primes distinguishing the two labels of length three. The minimal sets $(1,5)$ and $(2,3',3'')$ cover $I$. The sets $(1,3')$ and $(3'',5)$ leave the label of length two unused. Both families have maximum size two, since no singleton is admissible. Yet $e_4=1$. The recurrence below, followed by multiplication by $D_{14}/P$ through degree $T_{14}=105$, gives
\[
 f_I(q)\equiv (1+q^2)^2(165\,888+964\,608q)\pmod{(1+q^2)^3}.
\]
Write $f_I(q)=F(q^2)+qG(q^2)$ and expand both polynomials at $-1$ to second order. The linear factor above is nonzero at $\ii$, so $f_I$ contains exactly two copies of $\Phi_4$. Since $D_{14}$ contains three, $e_4=1<2=p_4$. Thus \emph{some} cannot replace \emph{every} in Theorem~\ref{forced}.

\par\medskip\noindent\emph{Computing the moments.} A partition with parts at most $i$ is encoded by $w=01^{m_1}\cdots01^{m_i}$, with $m_j$ the multiplicity of $j$. By \eqref{sites} the gap between holes $j$ and $j+1$ contains exactly $m_j$ particles. The omitted left tail consists of ones and the right tail of zeros, so all hook pairs lie in $w$. Put $h_k(w)=\#\{s:w_s=0,\ w_{s+k}=1\}$, using positions $1,\ldots,|w|$. For a finite set $A$ of positive distances from the end of the word, put
\[
 U_i(I,A)=\sum_{w}q^{\sum_{j=1}^i j m_j}
 \prod_{\ell\in I} h_{k_\ell}(w)
 \prod_{a\in A}\one_{\{a\le |w|,\ w_{|w|+1-a}=0\}},
\]
where the sum is over these words. A requested zero beyond the left boundary fails the test. Write $A^-=\{a-1:a\in A,\ a>1\}$. Splitting off the last bit for $i\ge1$ gives
\[
 U_i(I,A)=U_{i-1}(I,A^-)+
 \one_{1\notin A}q^i\sum_{J\subseteq I}
 U_i(I\setminus J,A^-\cup\{k_j:j\in J\}).
\]
A final zero means $m_i=0$. It satisfies any distance-one requirement and completes no pair. A final one requires $1\notin A$, adds $i$ to the area and completes the pairs selected by $J$. Their hole requirements merge, although the labels remain distinct. For $i=0$ the empty word gives $U_0(\varnothing,\varnothing)=1$ and all other entries vanish. The quantity $\sum_{\ell\in I} k_\ell+\sum_{a\in A}a$ never increases on the right. The recursion terminates coefficientwise. The first term decreases $i$ and every term with $q^i$ decreases the requested area, even when $J=A=\varnothing$. The coefficients of $U_N(I,\varnothing)$ through degree $N$ give all the required sums. We used $N=220$, exceeding $T_{20}=210$.

Theorem~\ref{poly} and this recurrence determine each mixed moment. The question of Anible and Keith \cite[\S5, question~2]{AK} remains open. Is there a simple formula for the generating function with all marks present?

\clearpage
\appendix
\section{A second proof using part multiplicities}\label{append}

We return to Theorem~\ref{poly}. Independent geometric part multiplicities give a second way to prove rationality, bound the poles of cumulants and compute their limits at infinity. The two proofs share \eqref{blocks}, the deduction of the common denominator from the pole bounds, the integrality argument, the use of singleton limits and the count at minimum size. The method below also allows us to prescribe the arm length of each marked cell.

\begin{lem}\label{windows}
Let $m_j$ be the multiplicity of the part $j$. Consider finite integer linear combinations $F$ of statistics
\begin{equation}\label{window}
 \sum_{i\ge a+1}\one_{m_i\ge h}\prod_{\nu=1}^a\one_{m_{i-\nu}=z_\nu},
 \qquad h\ge1,\quad z_\nu\ge0,\quad
 h+\sum_{\nu=1}^a(z_\nu+1)\le b ,
\end{equation}
where $a\ge0$ and all parameters are integers. Call each sum in \eqref{window} a basic statistic and assign it the value $\upsilon=1$ if every $z_\nu=0$, and $\upsilon=0$ otherwise. For a chosen representation of $F$, extend this rule by linearity. We shall show that $\upsilon(F)$ equals $-\lim_{q\to\infty}\br{F}$, independently of that representation. For statistics $F_i$ with bounds $b_i$ put $B=\sum b_i$. Their joint cumulant is rational with at most simple poles among roots of orders at most $B$. Its limit at infinity is zero for $r>1$ and $-\upsilon(F_i)$ for a singleton. The moment satisfies
\begin{equation}\label{windowresult}
 D_B M_I\in\Z[q],\qquad \lim_{q\to\infty}M_I(q)=(-1)^r\prod_i \upsilon(F_i).
\end{equation}
\end{lem}
\begin{proof}
For $0<q<1$ the Euler product for $P$ makes the variables $m_j$ independent, with $\Prob(m_j\ge h)=q^{jh}$. By multilinearity take one basic statistic per label. First restrict the centres $i$ to a finite range and expand the cumulant. At maximum centre $m$ there are $O_I((m+1)^{r-1})$ placements and any product of block probabilities is at most $q^m$ by the threshold at $m$. This justifies absolute summation, including the expansion of products of block moments. Also, all moments exist since each basic statistic is bounded by the number of occupied part sizes.

Only connected families of intervals $[i-a,i]$ remain, with adjacency defined by nonempty intersection. Distinct components use independent multiplicities. Anchoring the maximum at $m$ leaves finitely many relative arrangements since the total span is at most the sum of widths.

Fix an arrangement and introduce one variable $X_u$ per site, representing $q^u$ for $u\ge1$. Write each exact condition as the difference of the indicators for thresholds $z_\nu,z_\nu+1$. Within each block of \eqref{blocks}, a site $u$ contributes $X_u$ raised to the largest threshold prescribed there. Multiply across blocks, adding their exponents at repeated sites. An exponent of zero denotes the constant $1$, also at $X_u=0$. Every monomial contains $X_m$, and the total degree is at most $B$. Set $X_{m-j}=xy^j$, $j\ge0$. The resulting polynomial for the local cumulant has the form
\[
  L(x,y)=\sum_{b=1}^{B}\sum_{e\ge0} c_{be}x^by^e .
\]
\newpage Call a translate legal if all its intervals lie in the positive integers. For a legal translate use $(x,y)=(q^m,q^{-1})$. Suppose a translate with $m\ge1$ is illegal. The same substitution gives zero for the whole local polynomial. Indeed, follow a chain of intersecting windows from a window ending at $m$ until one first meets a nonpositive site. This window has positive centre, by its intersection with the preceding positive window or because it is the first window. Being an interval with positive centre, it contains zero as a noncentral site and tests an exact value there. The two threshold choices give the same factor $1$ at $X_0=1$, even after taking maxima with other thresholds in the block. The terms cancel. No distribution at a nonpositive index is required.

The cancellation is for each illegal translate, before geometric summation. For $0<q<1$ we may now sum over all $m\ge1$, since each of the finitely many monomials has a geometric tail with ratio $q^b$, $b\ge1$. The arrangement contributes
\begin{equation}\label{geosum}
 \sum_{b,e}c_{be}\,q^{-e}\frac{q^b}{1-q^b}.
\end{equation}
The possible singularity at zero disappears on returning to the legal translates, where each monomial contains a factor $q^m$ and the remaining exponents are nonnegative. Each denominator $1-q^b$ has simple zeros. The finite sum over all arrangements still has at most simple poles, even at a common zero of several denominators.

At infinity \eqref{geosum} tends to $-L(1,0)$. This evaluation agrees with a deterministic assignment of multiplicity $B$ at $m$ and zero elsewhere, since no threshold exceeds $B$. The local cumulant of constants vanishes in orders greater than one. For a singleton $L(1,0)=\upsilon$ on each basic statistic. Hence $\upsilon(F)=-\lim_{q\to\infty}\br{F}$ for every representation by linearity. Two representations of the same statistic agree for $0<q<1$, so their rational continuations and these limits agree. Only singleton blocks survive in the limit of the moment. At a root of order $d$ each polar block requires at least $d$ units of the sum $B$, so the moment order is at most $\lfloor B/d\rfloor$. Clearing the poles and using the integral series at zero proves \eqref{windowresult}.
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{poly}]
Fix an arm length $a$ with $0\le a\le k-1$. In a row of length $i\ge a+1$ the only possible cell is in column $i-a$. Exactly $z=\sum_{\nu=1}^a m_{i-\nu}$ shorter rows reach that column. The numbers of equal rows below the candidate cells run once through $0,\ldots,m_i-1$. Thus a cell of leg $k-1-a$ is present exactly once in this group of rows if
\begin{equation}\label{arm}
 z<k-a\le z+m_i ,
\end{equation}
and otherwise is absent. Prescribe the earlier multiplicities of sum $z<k-a$ and put $h=k-a-z$. In \eqref{window} the bound is exactly $h+z+a=k$. Only the all-zero prescription contributes to $\upsilon$, so each arm gives $1$ and $H_k$ gives $k$. Lemma~\ref{windows} gives the polynomial, its degree and leading coefficient. The minimal-area count in the first proof of Theorem~\ref{poly} gives its order and lowest coefficient. Prescribing an arm length for any label replaces the factor $k$ by $1$ in the leading coefficient, although the order at zero can increase. For example, two hooks of length two with arm lengths zero and one first occur together at area four. The three diagrams of area three have at most one hook of length two, and the square of area four has both.
\end{proof}

\clearpage
\phantomsection

\end{document}